\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{076ac78e18848d1d2209a271c46e5a05806d553d20281ab8f6a5fa5295450065}

\newcommand{\N}{\mathbb N}

\newcommand{\card}[1]{\##1}
\newcommand{\iv}[1]{[#1]}
\newcommand{\cost}{\operatorname{cost}}

\title{The randomised minimax value of dynamic emptiness for memoryless algorithms and index sizes for disjointness}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Dynamic emptiness and index sizes for disjointness}

\hypersetup{
  pdftitle={The randomised minimax value of dynamic emptiness for memoryless algorithms and index sizes for disjointness},
  pdfauthor={Yifeng Li},
  pdfsubject={A table F in a set K of N positions undergoes updates, and after each an algorithm decides by queries whether it is empty. For memoryless algorithms, which keep only the updates, overwritten bits and earlier answers, the zero-error randomised minimax value for T updates is the maximum over k <= min(T,N) of (N-k)H\_k + max(k-1,0), for deletions and for arbitrary updates; we also determine the least cost with known future updates. For deciding whether E and W are disjoint, \#W = d, by q queries from an index of E, we characterise the indices when E minus W is given, find the least number of index values on large ground sets, and bound it without E minus W. All statements are proved in Lean 4.},
  pdfkeywords={dynamic data structures, decision trees, emptiness, randomised query complexity, systematic data structures, set disjointness, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
A table $F\subseteq K$, $\card K=N$, undergoes updates, and after each an algorithm decides by
queries whether it is empty. For memoryless algorithms, which keep only the updates, overwritten
bits and earlier answers, the zero-error randomised minimax value for $T$ updates is
$\max_{k\le\min(T,N)}((N-k)H_k+\max(k-1,0))$, for deletions and for arbitrary updates; we also
determine the least cost with known future updates. For deciding $E\cap W=\emptyset$, $\card W=d$, by
$q$ queries from an index of $E$, we characterise the indices when $E\setminus W$ is given, find the
least number of index values on large ground sets, and bound it without $E\setminus W$. All
statements are proved in Lean~4.
\end{abstract}

\keywords{dynamic data structures, decision trees, emptiness, randomised query complexity,
systematic data structures, set disjointness, formal verification}

This note registers the six theorems of batch \texttt{B0093} of \cite{clarelab2026math}. They
concern decision trees that decide emptiness: of a table under updates, and of the intersection of a
set with a query set. Each theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

For a statement $P$ we write $\iv P=1$ if $P$ holds and $\iv P=0$ otherwise, and for a set $E$ we
write $\chi_E(i)=\iv{i\in E}$. For $n\in\N$, $H_n=\sum_{m=1}^{n}1/m$ is the $n$th harmonic number. As
in the Lean statements, the sets $K$, $I$ and $S$ below lie in the universe \texttt{Type} of Lean.

\emph{Decision trees.} A decision tree over a set $Q$ is a leaf labelled by an element of $\{0,1\}$
or a node labelled by an element of $Q$ with one subtree for each answer in $\{0,1\}$. On
$x\colon Q\to\{0,1\}$ it passes from each node $v$ to the subtree of the answer $x(v)$ and returns
the label of the leaf it reaches; its number of queries on $x$ is the number of nodes on this path,
counted with repetition, and its set of queried elements is the set of their labels.

\emph{Dynamic emptiness.} Let $K$ be a finite set with $N$ elements. A table is a subset
$F\subseteq K$ and an update is a pair $u=(i,b)\in K\times\{0,1\}$, a deletion if $b=0$; it turns $F$
into $F\cdot u=F\cup\{i\}$ if $b=1$ and $F\cdot u=F\setminus\{i\}$ if $b=0$. For a table $F$ and
updates $\sigma=(u_1,\dots,u_m)$ with $u_j=(i_j,b_j)$ let $F_0=F$, $F_j=F_{j-1}\cdot u_j$,
$F\cdot\sigma=F_m$, $\beta_j=\iv{i_j\in F_{j-1}}$, and let the transcript $\tau_j$ be the list of the
entries $(u_l,\beta_l,\iv{F_l=\emptyset})$ for $l\le j$. A \emph{memoryless algorithm} $O$ assigns to
every finite list $\tau$ of such entries, every update $u$ and every $\beta\in\{0,1\}$ a decision tree
$O(\tau,u,\beta)$ over $K\times\{0,1\}$; at the update $u$ of a table $G$, the query $(k,1)$ returns
$\iv{k\in G}$ and the query $(k,0)$ returns $\iv{k\in G\cdot u}$. Its cost $\cost(O,F,\sigma)$ is the
sum over $j\le m$ of the numbers of queries of $O(\tau_{j-1},u_j,\beta_j)$ at the update $u_j$ of
$F_{j-1}$. For a class $P$ of updates (the deletions or all updates) and $T\in\N$, $O$ is
\emph{zero-error for $P$ up to $T$} if for every table $F$, every sequence $\sigma$ of fewer than $T$
updates in $P$ and every $u=(i,b)\in P$, the tree $O(\tau(F,\sigma),u,\iv{i\in F\cdot\sigma})$ returns
$\iv{(F\cdot\sigma)\cdot u=\emptyset}$ at the update $u$ of $F\cdot\sigma$, where $\tau(F,\sigma)$ is the
transcript of all of $\sigma$. A rational $q$ is \emph{achievable for $(P,T)$} if there are a finite
set $A$, memoryless algorithms $O_a$, each zero-error for $P$ up to $T$, and rationals $w_a\ge0$ with
$\sum_aw_a=1$ such that $\sum_aw_a\cost(O_a,F,\sigma)\le q$ for every table $F$ and every sequence
$\sigma$ of at most $T$ updates in $P$. Let
\[
  V(N,T)=\max_{0\le k\le\min(T,N)}\bigl((N-k)H_k+\max(k-1,0)\bigr).
\]

\begin{theorem}[Randomised minimax value of dynamic emptiness for memoryless algorithms]\label{thm:minimax}
Let $K$ be a finite set with $N$ elements.
\begin{enumerate}
\item For every $T\in\N$, $V(N,T)$ is the least rational number achievable for (deletions, $T$), and
  it is the least rational number achievable for (all updates, $T$).
\item There are memoryless algorithms $O_\pi$, indexed by the permutations $\pi$ of $K$, each
  zero-error for all updates up to every $T\in\N$, such that
  $\frac1{N!}\sum_\pi\cost(O_\pi,F,\sigma)\le V(N,m)$ for every table $F$ and every sequence $\sigma$ of
  $m$ updates.
\end{enumerate}
\end{theorem}

A \emph{clairvoyant algorithm} $C$ assigns to every finite list $\tau$ of entries, every update $u$,
every $\beta\in\{0,1\}$ and every finite list $\rho$ of updates a decision tree $C(\tau,u,\beta,\rho)$
over $K$. It is \emph{correct on $(F,\sigma)$} if for every $j\le m$ the tree
$C(\tau_{j-1},u_j,\beta_j,(u_{j+1},\dots,u_m))$ returns $\iv{F_j=\emptyset}$ on $\chi_{F_j}$, and
$\cost_C(F,\sigma)$ is the sum over $j\le m$ of its numbers of queries on $\chi_{F_j}$. Let
$M_j=\emptyset\cdot(u_1,\dots,u_j)$. If $M_j=\emptyset$ for some $j\ge1$ and $j$ is the least such,
let $\kappa(\sigma)=\card{(K\setminus\{i_1,\dots,i_j\})}$; otherwise let $\kappa(\sigma)=0$.

\begin{theorem}[Least number of queries for dynamic emptiness with known future updates]\label{thm:clairvoyant}
Let $K$ be a finite set with $N$ elements and $\sigma$ a finite sequence of updates.
\begin{enumerate}
\item $\kappa(\sigma)$ is the least $q\in\N$ for which some clairvoyant algorithm $C$ is correct on
  $(F,\sigma)$ and has $\cost_C(F,\sigma)\le q$ for every table $F$.
\item Every clairvoyant algorithm $C$ that is correct on $(F,\sigma)$ for every table $F$ has
  $\cost_C(\emptyset,\sigma)\ge\kappa(\sigma)$.
\item For every nonempty list $(i_1,\dots,i_m)$ of elements of $K$, the deletions
  $((i_1,0),\dots,(i_m,0))$ have $\kappa=N-1$.
\end{enumerate}
\end{theorem}

\emph{Indices.} Let $I$ and $S$ be sets, $d,q,r\in\N$ and $\delta=\max(d-q,0)$. An index is a map $c$
from the finite subsets of $I$ to $S$. A map $p$ assigning to $s\in S$ and finite $W,H\subseteq I$ a
decision tree $p(s,W,H)$ over $I$ \emph{decides with complement} for $(d,q)$ with $c$ if for every
finite $W\subseteq I$ with $\card W=d$ and every finite $E\subseteq I$ the tree $p(c(E),W,E\setminus W)$
returns $\iv{E\cap W=\emptyset}$ on $\chi_E$ after at most $q$ queries. A map $p$ assigning to $s\in S$
and finite $W\subseteq I$ a decision tree $p(s,W)$ over $I$ \emph{decides} for $(d,q)$ with $c$ if for
all such $W$ and $E$ the tree $p(c(E),W)$ returns $\iv{E\cap W=\emptyset}$ on $\chi_E$ after at most $q$
queries, and it \emph{decides with probes} for $(d,q,r)$ with $c$ if for all such $W$ and $E$ the tree
$p(c(E),W)$ returns $\iv{E\cap W=\emptyset}$ on $\chi_E$ and its set of queried elements on $\chi_E$
has at most $q$ elements in $W$ and at most $r$ elements outside $W$.

\begin{theorem}[Indices that decide whether $E\cap W=\emptyset$ from $E\setminus W$ with $q$ queries]\label{thm:char}
For all sets $I$ and $S$, all $d,q\in\N$ and every index $c$, some $p$ decides with complement for
$(d,q)$ with $c$ if and only if for all disjoint finite $H,W\subseteq I$ with $\card W=d$ there is
$V\subseteq W$ with $\card V\ge\delta$ such that $c(H\cup X)\ne c(H)$ for every nonempty $X\subseteq V$.
\end{theorem}

For $s,m\in\N$ let $r_s(0,m)=m$, let $r_s(j+1,m)$ be the $(sm)$-fold iterate of
$n\mapsto r_s(j,n)+1$ at $0$, and let $b_s(0,m)=m$ and $b_s(k+1,m)=r_s(k+1,b_s(k,m))$.

\begin{theorem}[Least number of index values for deciding whether $E\cap W=\emptyset$ from $E\setminus W$ with $q$ queries]\label{thm:minsize}
\leavevmode
\begin{enumerate}
\item Let $I$ be a finite set and $d,q\in\N$. If $\card I\ge b_{\delta+1}(\delta,\delta+d)$, then the
  least $k\in\N$ such that for some index $c$ with values in $\{0,\dots,k-1\}$ some $p$ decides with
  complement for $(d,q)$ with $c$ is $\delta+1$.
\item Let $I$ and $S$ be finite sets, $d,q,n\in\N$ with $q\le d$ and $\card S=\delta+1$, and let $p$
  decide with complement for $(d,q)$ with an index $c$. If
  $\card I\ge b_{\delta+1}(n+\delta+1,n+\delta+d)$, then there are $U\subseteq I$ with
  $\card U=n+\delta+d$ and $f\colon\N\to S$ such that $c(A)=f(\card A)$ for every $A\subseteq U$ with
  $\card A\le n+\delta+1$; for every $i\le n$ the map $j\mapsto f(i+j)$ is a bijection from
  $\{0,\dots,\delta\}$ onto $S$ and $f(i+\delta+1)=f(i)$; and for all disjoint $H,W\subseteq U$ with
  $\card H\le n$ and $\card W=d$ the tree $p(c(H),W,H)$ makes exactly $q$ queries on $\chi_H$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Number of index values for deciding whether $E\cap W=\emptyset$ with $q$ queries]\label{thm:volume}
Let $I$ and $S$ be finite sets, $d,q\in\N$, and let $p$ decide for $(d,q)$ with an index $c$. Then
\[
  \sum_{i\le dt}\binom{\card U}{i}\le\card S\sum_{i\le qt}\binom{\card U}{i}
\]
for all disjoint $D,U\subseteq I$ with $\card D\ge d$ and every $t\in\N$, and $2^{\delta t}\le\card S$
for every $t\in\N$ with $d+3dt\le\card I$.
\end{theorem}

\begin{theorem}[Number of index values for deciding whether $E\cap W=\emptyset$ with limited queries inside and outside $W$]\label{thm:probes}
Let $I$ be a finite set.
\begin{enumerate}
\item Let $S$ be a finite set, $d,q,r\in\N$ with $q<d$, and let $p$ decide with probes for $(d,q,r)$
  with an index $c$. Then $(2^d)^t\le\card S\,(2^d-1)^t$ for every $t\in\N$ with
  $t(d+r)\le\card I+r$. If $\card S\le2$, then for every $W\subseteq I$ with $\card W=d$ the set of
  elements queried by $p(c(\emptyset),W)$ on $\chi_\emptyset$ has at least $\card I-d$ elements.
\item For all $d,b,r\in\N$ with $d\ge1$ and $\card I\le b(r+1)$ there are an index $c$ with values in
  $\{0,1\}^b$ and a map $p$ that decides with probes for $(d,d-1,r)$ and decides for $(d,d-1+r)$ with $c$.
\item For all $b,r\in\N$, there are an index $c$ with values in $\{0,1\}^b$ and a map $p$ that decides
  with probes for $(1,0,r)$ with $c$ if and only if $\card I\le b(r+1)$.
\end{enumerate}
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:minimax,thm:clairvoyant}.} In the cell probe model, \cite[Section~1.3,
p.~474]{BLAdapt} calls an update algorithm memoryless if it is non-adaptive and the contents it
writes into a cell depend only on the update and the current contents of that cell, and
\cite[Theorem~1.3, p.~476]{BLAdapt} shows that with such updates every data structure for set
disjointness, where a set is preprocessed, elements are inserted into an initially empty second set
and the query asks whether the two sets are disjoint, has query time $\Omega(n/w)$. The memoryless
algorithms of \cref{thm:minimax} query adaptively within an update and keep across updates only the
updates, the bits they overwrote and the earlier answers. New are the exact value $V(N,T)$, the same
for deletions and for arbitrary updates, and the family $(O_\pi)_\pi$ whose average cost on every
sequence of $m$ updates is at most $V(N,m)$, and the exact cost $\kappa(\sigma)$ with known future updates, which is $N-1$ for
every nonempty sequence of deletions.

\emph{\Cref{thm:char,thm:minsize,thm:volume,thm:probes}.} \cite[Section~1, p.~2]{GHLPYSketch}
describes systematic data structures, which store the input verbatim together with $r$ additional
bits and answer a query by probes to the input, and \cite[Theorem~5.1, p.~32]{GHLPYSketch} bounds from
below the total number of probes in the worst case of such a structure, for $r$ in a given range,
that answers a fixed sequence of set disjointness queries on $n$ given subsets of $\{1,\dots,n\}$
with probability at least $99/100$; its query-with-sketch algorithms
\cite[Definition~2.1, p.~13]{GHLPYSketch} compute one function of an input $X$ from a sketch of $X$ by
adaptive probes to $X$. The theorems here concern deciding, for one set $E\subseteq I$ and the sets $W$
of size $d$, whether $E\cap W=\emptyset$ from an index $c(E)$ with $\card S$ values by queries to
$\chi_E$, in \cref{thm:char,thm:minsize} with $E\setminus W$ also given. New are the
characterisation of \cref{thm:char} when $E\setminus W$ is given, the least number $\delta+1$ of index
values on large ground sets and the periodic structure of indices of that size in \cref{thm:minsize},
the bounds of \cref{thm:volume} without $E\setminus W$, and, under separate limits on the queries
inside and outside $W$, the bounds of \cref{thm:probes}(a), the construction of (b) and the
criterion of (c) for $d=1$ and $q=0$.

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0093} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0093}{\texttt{\rev}}. The file
\path{batches/B0093/B0093/Statements/Main.lean} defines decision trees as
\texttt{B0093.DecisionTree}, memoryless and clairvoyant algorithms as
\texttt{B0093.MemorylessAlgorithm} and \texttt{B0093.ClairvoyantAlgorithm}, achievability as
\texttt{B0093.AchievesExpectedCost}, $V(N,T)$ and $\kappa$ as \texttt{B0093.minimaxValue} and
\texttt{B0093.clairvoyantValue}, the three ways of deciding as \texttt{B0093.DecidesWithComplement},
\texttt{B0093.DecidesWithIndex} and \texttt{B0093.DecidesWithProbes}, $b_s$ as
\texttt{B0093.iteratedRamseyBound}, and the statements of
\cref{thm:minimax,thm:clairvoyant,thm:char,thm:minsize,thm:volume,thm:probes} as the propositions
\texttt{B0093.Statements.MemorylessMinimax}, \texttt{B0093.Statements.ClairvoyantOptimum},
\texttt{B0093.Statements.ComplementCharacterisation}, \texttt{B0093.Statements.MinimumIndexSize},
\texttt{B0093.Statements.IndexSizeWithoutComplement} and
\texttt{B0093.Statements.ProbeLimitedIndexSize}. The file \path{batches/B0093/B0093/Verify.lean}
proves them as the theorems \texttt{B0093.R0216}, \texttt{B0093.R0217}, \texttt{B0093.R0218},
\texttt{B0093.R0219}, \texttt{B0093.R0220} and \texttt{B0093.R0221} and prints their axioms.
For each of the six theorems the build prints the line ``depends on axioms: [propext,
Classical.choice, Quot.sound]''. The batch depends on Mathlib alone and is built with Lean~4 version~4.36.0 and Mathlib at
commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

@misc{clarelab2026math,
  author    = {{clareLab}},
  shortauthor = {{ClareLab}},
  title     = {{clareLab/math}},
  howpublished = {GitHub repository, commit 076ac78e},
  year      = {2026},
  url       = {https://github.com/clareLab/math}
}

@article{BLAdapt,
  author={Brody, Joshua and Larsen, Kasper Green},
  title={Adapt or Die: Polynomial Lower Bounds for Non-Adaptive Dynamic Data Structures},
  journaltitle={Theory of Computing},
  volume={11}, number={19}, year={2015}, pages={471--489},
  doi={10.4086/toc.2015.v011a019}
}

@misc{GHLPYSketch,
  author={Garg, Sumegha and He, Songhua and Li, Yuanzhi and Papakonstantinou, Periklis A. and Yang, Xin},
  title={Systematic Data Structure Lower Bounds via the Query-with-Sketch Model},
  year={2026},
  eprinttype={arxiv}, eprint={2609.18024v1}
}

\end{document}